\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amsfonts, amssymb, amsthm}
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{paralist}
 \usepackage[colorlinks=true]{hyperref}
\hypersetup{urlcolor=blue, citecolor=red, pdftitle={On supercongruences for the polynomials g\_n(x)}, pdfauthor={Zhi-Wei Sun}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\def\pmod #1{\ ({\rm{mod}}\ #1)}
\def\Z{\mathbb Z}
\def\N{\mathbb N}

\def\Q{\mathbb Q}
\def\zp{\Z^+}

\def\bg{\bigg}
\def\({\bg(}
\def\){\bg)}
\def\t{\text}
\def\f{\frac}
\def\mo{{\rm{mod}\ }}
\def\pmod#1{\ (\mo\ #1)}

\def\bi{\binom}

\def\eq{\equiv}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\allowdisplaybreaks[2]

\begin{document}
\hbox{Preprint}
\medskip

\title[Supercongruences for the polynomials $g_n(x)$]
{Supercongruences for the polynomials $g_n(x)$}
\author{Zhi-Wei Sun}
\address{School of Mathematics, Nanjing University, Nanjing 210093, People's Republic of China}
\email{zwsun@nju.edu.cn}

\begin{abstract}
In this paper we confirm two previous conjectures of the author
concerning the polynomials $g_n(x)=\sum_{k=0}^n\binom nk^2\binom{2k}{k}x^k$
$(n=0,1,2,\ldots)$. For any prime $p>3$, we determine $\sum_{k=0}^{p-1}g_k(1)/(\pm3)^k$
modulo $p^2$, and prove that if $p=x^2+3y^2$ with $x,y\in\mathbb Z$ and $x\equiv1\pmod3$
then 
$$x\equiv\sum_{k=0}^{p-1}(k+1)\frac{g_k(1)}{3^k}
\equiv\sum_{k=0}^{p-1}(k+1)\frac{g_k(1)}{(-3)^k}\pmod{p^2}.$$
 In the proof we use Beukers' modular-form
supercongruences in the split-prime case and a finite polynomial
calculation in the inert-prime case. For any prime $p>5$, we deduce that
$(g_{pn}(-1)-g_n(-1))/(pn)^3$ is a $p$-adic integer for each positive integer $n$.
\end{abstract}
\maketitle

\section{Introduction}
\setcounter{equation}{0}

 Let $\N=\{0,1,2,\ldots\}$ and
$\zp=\{1,2,\ldots\}$. For any prime $p$, we write $\Zp$ and $\Qp$ for the ring
of $p$-adic integers and the field of $p$-adic numbers, respectively.
We use the $p$-adic valuation $v_p$ with $v_p(p)=1$ and $v_p(0)=+\infty$.
A congruence $a\equiv b\pmod{p^s}$ in $\Qp$ means
$a-b\in p^s\Zp$. For any odd prime $p$, $(\frac ap)$ denotes the Legendre
symbol. Congruences of polynomials are understood coefficientwise.

For $n\in\N$, recall the polynomials
\[
 g_n(x)=\sum_{k=0}^n\bi nk^2\bi{2k}{k}x^k
\]
introduced in \cite{SunG}. The author \cite{SunG} proved that
$$\sum_{k=1}^{p-1}\f{g_k(-1)}k\eq0\pmod{p^2}
\ \ \t{and}\ \ \sum_{k=1}^{p-1}\f{g_k(-1)}{k^2}\eq0\pmod p.$$
Guo, Mao and Pan \cite{GMP} confirmed the author's conjecture that
$$\f1n\sum_{k=0}^{n-1}(4k+3)g_k(x)\in\Z[x]\ \ \t{for all}\ n\in\Z^+.$$
Mu and the author \cite{MS} proved that 
$$\f1{n^2}\sum_{k=0}^{n-1}(8k^2+12k+5)g_k(-1)$$
is an odd integer for every $n\in\Z^+$, which was conjectured by the author \cite{SunG}.

Write $g_n=g_n(1)$ for $n\in\N$.
For any prime $p>3$, put
\[
 S_\pm=\sum_{k=0}^{p-1}\frac{g_k}{(\pm3)^k}\ \ \t{and}\ \ 
 T_\pm=\sum_{k=0}^{p-1}\frac{(k+1)g_k}{(\pm3)^k}.
\]

Now we state our first theorem.

\begin{theorem}\label{thm:trunc}
Let $p>3$ be a prime.
\begin{compactenum}[(i)]
\item If $p=x^2+3y^2$ with $x,y\in\Z$ and $x\equiv1\pmod3$,
then
\begin{equation}\label{eq:splitS}
 S_+\equiv S_-\equiv 2x-\frac{p}{2x}\pmod{p^2}
\end{equation}
and
\begin{equation}\label{eq:splitT}
 T_+\equiv T_-\equiv x\pmod{p^2}.
\end{equation}
\item If $p\equiv2\pmod3$, then
\begin{equation}\label{eq:inert}
 2S_+\equiv-S_-\equiv
 \frac{3p}{\binom{(p+1)/2}{(p+1)/6}}\pmod{p^2}.
\end{equation}
\end{compactenum}
\end{theorem}

Theorem \ref{thm:trunc} confirms \cite[Conjecture 1.2]{SunJNT}
(see also \cite[Conjecture 59]{SunOpen}). The congruence
\eqref{eq:splitS} is a consequence of the general
CM supercongruences of Beukers \cite{Beukers}, as will be
verified in Section~3. Our approach to \eqref{eq:splitT} and
\eqref{eq:inert} uses the finite Wronskian congruence
in Lemma~\ref{lem:wronskian}. In particular, the proof in the
inert-prime case does not require a CM supercongruence or
a $p$-adic gamma evaluation.

We also consider the signed values $g_n(-1)$.
The author \cite[Theorem~1.3]{SunLucas} proved that
\[
 g_{pn}(-1)-g_n(-1)\in p^3n^2\Zp\qquad(p>5,\ n\in\zp)
\]
and posed the stronger cubic dilation congruence
\cite[Conjecture~5.6]{SunLucas}. The latter follows from
the recent preprint of Pineda Montoya and Men\dj{}u\v{s}i\'c
\cite{PMM}, whose Theorem A even applies to the mixed
binomial sum in \eqref{eq:mixed} below. We record the consequence
and give another deduction using their Theorem B.

\begin{theorem}\label{thm:dilation}
Let $p>5$ be a prime. For any $n\in\zp$, we have
\begin{equation}\label{eq:dilation}
 g_{pn}(-1)-g_n(-1)\in(pn)^3\Zp.
\end{equation}
\end{theorem}

For completeness, the identity in \cite[Remark~5.6]{SunLucas}
can be obtained by expanding a signed multinomial sum.
In fact,
\[
 g_n(-1)=\sum_{a+b+c=n}(-1)^{a+b}
            \left(\frac{n!}{a!b!c!}\right)^2
  =(-1)^n\sum_{j=0}^n\binom nj^2
      \sum_{c=0}^j(-1)^c\binom jc^2,
\]
where the first sum is over nonnegative integers.
The inner sum is the coefficient of $t^j$ in $(1-t^2)^j$.
Consequently,
\begin{equation}\label{eq:mixed}
\begin{split}
 (-1)^ng_n(-1)
 &=\sum_{0\le2k\le n}(-1)^k\binom n{2k}^{\!2}\binom{2k}k\\
 &=\sum_{0\le2k\le n}(-1)^k\binom nk\binom n{2k}
                                      \binom{n-k}k.
\end{split}
\end{equation}
The last sum is the mixed-weight example in Section~9 of
\cite{PMM}. Since $p$ is odd, its dilation congruence
implies \eqref{eq:dilation}. In Section~4 we give a direct
proof in terms of the defining sum for $g_n(-1)$, using the
shifted central coefficients in \cite[Theorem B]{PMM} instead.
Both deductions rely on results stated in that preprint, which
has not been peer reviewed as of the writing of this paper.

\section{A finite Wronskian congruence}
\setcounter{equation}{0}

Throughout Sections~2 and 3, $p>3$ is prime. Put
\[
 F_p(z)=\sum_{k=0}^{p-1}g_kz^k\ \ \t{and}\ \ 
 U_\pm=2T_\pm-S_\pm
       =\sum_{k=0}^{p-1}\frac{(2k+1)g_k}{(\pm3)^k}.
\]
We use the ordinary polynomial derivative and write
$\theta=z\,d/dz$. The sequence $(g_n)_{n\ge0}$ satisfies
\begin{equation}\label{eq:recurrence}
 (n+1)^2g_{n+1}=(10n^2+10n+3)g_n-9n^2g_{n-1}
 \qquad(n\ge1),
\end{equation}
with $g_0=1$ and $g_1=3$; see also \cite[Section~8.7]{Beukers}.
One elementary verification is as follows. With
$f(n,k)=\binom nk^2\binom{2k}k$ (taken as zero outside
$0\le k\le n$), set
\[
 R(n,k)=\frac{k^3(3k-4n-4)}{(n+1)^2}
             \binom{n+1}{k}^{\!2}\binom{2k}k .
\]
Direct cancellation of factorials gives, for $0\le k\le n$,
\begin{align*}
 &(n+1)^2f(n+1,k)-(10n^2+10n+3)f(n,k)
     +9n^2f(n-1,k)\\
 &\hspace{30mm}=R(n,k+1)-R(n,k).
\end{align*}
At $k=0$ the lower boundary is zero, whereas
$R(n,n+1)=-(n+1)^2\binom{2n+2}{n+1}$.
Summing over $k$ and adding the missing term $k=n+1$
proves \eqref{eq:recurrence}.

Let
\[
 \mathcal L=\theta^2-z(10\theta^2+10\theta+3)
                   +9z^2(\theta+1)^2.
\]
The recurrence gives the formal identity
$\mathcal L F=0$ for $F(z)=\sum_{k\ge0}g_kz^k$.
Furthermore, the two nonzero possible coefficients of
$\mathcal L F_p$ are those at degrees $p$ and $p+1$.
They are $-p^2g_p$ and $9p^2g_{p-1}$, respectively. Thus
\begin{equation}\label{eq:truncatedDE}
 \mathcal L F_p\equiv0\pmod{p^2}.
\end{equation}

\begin{lemma}\label{lem:wronskian}
For either choice of sign, we have
\begin{equation}\label{eq:wronskian}
 S_\pm U_\pm\equiv p\left(\frac p3\right)\pmod{p^2}.
\end{equation}
\end{lemma}

\begin{proof}
Set $Y(z)=F_p(z)$, $Z(z)=z^{-1}F_p(1/(9z))$, and
$A(z)=z(1-z)(1-9z)$. For a Laurent polynomial $V$, one has
\[
 \mathcal L V=z\big((A V')'+(9z-3)V\big).
\]
The substitution $w=1/(9z)$ gives
\[
 \mathcal L_z\big(z^{-1}Y(w)\big)=9z\,\mathcal L_wY(w),
\]
as follows from
$\theta_z(z^{-1}Y(w))=-z^{-1}(\theta_w+1)Y(w)$.
By \eqref{eq:truncatedDE}, both $Y$ and $Z$ satisfy
the self-adjoint equation
$(AV')'+(9z-3)V\equiv0\pmod{p^2}$ in $\Zp[z,z^{-1}]$.
In particular their Wronskian
\[
 W(z)=A(z)(Y(z)Z'(z)-Y'(z)Z(z))
\]
satisfies
\[
 W'(z)=Y(z)(AZ')'-Z(z)(AY')'\equiv0\pmod{p^2}.
\]
The exponents in $W$ lie between $-p$ and $p$.
Since every nonzero integer $j$ with $|j|<p$ is a $p$-adic unit,
$W(z)$ is congruent modulo $p^2$ to a linear combination
of $z^{-p}$, $1$, and $z^p$.
The coefficients of $z^{-p}$ and $z^p$, obtained from the
extreme terms of $Y$ and $Z$, are
$-p g_{p-1}/9^{p-1}$ and $-9p g_{p-1}$.
As $W(1)=0$, we obtain
\[
 W(z)\equiv
 p g_{p-1}\left(9+9^{1-p}-9^{1-p}z^{-p}-9z^p\right)
 \pmod{p^2}.
\]
Also,
\[
\begin{split}
 g_{p-1}&\equiv\sum_{k=0}^{(p-1)/2}\binom{2k}k
 \equiv\sum_{k=0}^{(p-1)/2}\binom{(p-1)/2}{k}(-4)^k\\
 &=(-3)^{(p-1)/2}\equiv\left(\frac p3\right)\pmod p,
\end{split}
\]
where we used $\binom{p-1}{k}^2\equiv1\pmod p$,
$p\mid\binom{2k}{k}$ for $(p-1)/2<k<p$, and
quadratic reciprocity. Hence, on putting
$\varepsilon=(\frac p3)$,
\begin{equation}\label{eq:Wform}
 W(z)\equiv p\varepsilon(10-z^{-p}-9z^p)\pmod{p^2}.
\end{equation}
For $z_0=\pm1/3$ we have $w=z_0$ and
\[
 Z(z_0)=z_0^{-1}Y(z_0),\qquad
 Z'(z_0)=-z_0^{-2}Y(z_0)-z_0^{-1}Y'(z_0).
\]
Therefore
\[
 W(z_0)=-\frac{A(z_0)}{z_0^2}
             Y(z_0)(Y(z_0)+2z_0Y'(z_0)).
\]
At $z_0=1/3$ the prefactor $-A(z_0)/z_0^2$ is $4$,
and at $z_0=-1/3$ it is $16$. The right-hand side of
\eqref{eq:Wform} is congruent to $4p\varepsilon$ and
$16p\varepsilon$ at these two arguments, respectively,
by Fermat's little theorem. Dividing by the corresponding
unit proves \eqref{eq:wronskian}.
\end{proof}

\section{Proof of Theorem \ref{thm:trunc}}
\setcounter{equation}{0}

\subsection{The split-prime case}

We give the precise application of Beukers' result
\cite[Corollary~4.3 and Section~8.7]{Beukers}
(the numbering here refers to arXiv:2403.03301v3).
For $\tau$ in the upper half-plane let $q=e^{2\pi i\tau}$,
$\eta(\tau)=q^{1/24}\prod_{j\ge1}(1-q^j)$, and
$\eta_d=\eta(d\tau)$.
The modular parametrization of the generating series $F$
for the case Zagier C in \cite{Beukers} is
\[
 t(\tau)=\left(\frac{\eta_6^2\eta_1}{\eta_2^2\eta_3}\right)^4
 \ \ \t{and}\ \ 
 \Theta(\tau)=\frac{\eta_3\eta_2^6}{\eta_1^3\eta_6^2}.
\]
Here $t$ is a Hauptmodul of $\Gamma_0(6)$, and
$\Theta(\tau)=F(t(\tau))$ as a power series at the cusp at
infinity. The weight-one form $\Theta$ has character
$\chi(d)=(\frac{-3}{d})$ (the Kronecker symbol).
As noted in \cite[Remark~1.3]{Beukers}, this case satisfies
his Assumption (I). The CM values from \cite[Section~8.7]{Beukers}
are
\begin{equation}\label{eq:CMvalues}
 t\left(\frac{3+\sqrt{-3}}6\right)=-\frac13
 \ \ \t{and}\ \ 
 t\left(\frac{3+\sqrt{-3}}{12}\right)=\frac13 .
\end{equation}

We recall the particular assertion of
\cite[Corollary~4.3 and the proof of Theorem~1.7]{Beukers}
needed here. For a quadratic imaginary $\alpha$ in the upper
half-plane such that $t(\alpha)\in\Zp$, if, for some integer
$k$, the value
\[
 \vartheta=\chi(p)p\frac{\Theta(\alpha)}
                               {\Theta((\alpha+k)/p)}
\]
is algebraic and is a unit in a chosen $p$-adic embedding,
then $F_p(t(\alpha))\equiv\vartheta\pmod{p^2}$.
Indeed, the displayed value is a root of the polynomial
constructed in \cite[Section~4]{Beukers}, and his Corollary~4.3
applies. We shall check this condition directly at both
points in \eqref{eq:CMvalues}.

Suppose $p=x^2+3y^2$ with $x,y\in\Z$ and $x\equiv1\pmod3$. Then
$p\equiv1\pmod3$. Fix an embedding of $\Q(\sqrt{-3})$ into
$\Qp$; take the sign of $y$ such that
$\varpi=x+y\sqrt{-3}$ is a unit. This is possible because
$\varpi\bar\varpi=p$ and $2x$ is prime to $p$.
For $D=6,12$ put
\[
 \alpha=\frac{3+\sqrt{-3}}D,\qquad c=-Dy,\qquad d=x+3y.
\]
Then $c\alpha+d=\bar\varpi$, $6\mid c$, $\chi(d)=1$,
and $|c\alpha+d|^2=p$ in the complex embedding.
Moreover $c|\alpha|^2=-12y/D$ and
$c(\alpha+\bar\alpha)=-6y$ are integers.
Since $x$ and $y$ are coprime, and $p>3$,
$\gcd(c,d)=1$: a common divisor divides
$(c\alpha+d)(c\bar\alpha+d)
 =c^2|\alpha|^2+cd(\alpha+\bar\alpha)+d^2=p$,
while $p\nmid c$.
Choose integers $a,b$ with $ad-bc=1$. The matrix with
rows $(a,b)$ and $(c,d)$ belongs to $\Gamma_0(6)$, and
\[
 \frac{a\alpha+b}{c\alpha+d}=\frac{\alpha+k}{p},
 \qquad
 k=ac|\alpha|^2+bc(\alpha+\bar\alpha)+bd\in\Z.
\]
The transformation law of $\Theta$ now gives
\[
 \Theta((\alpha+k)/p)=\chi(d)(c\alpha+d)\Theta(\alpha)
                     =\bar\varpi\Theta(\alpha).
\]
The ratio in Beukers' assertion is therefore
$p/\bar\varpi=\varpi$, since $\chi(p)=1$.
Both arguments $t(\alpha)=\pm1/3$ are $p$-adic integers,
so
\begin{equation}\label{eq:unitroot}
 S_+\equiv S_-\equiv\varpi\pmod{p^2}.
\end{equation}
The equalities $\varpi+\bar\varpi=2x$ and $\varpi\bar\varpi=p$ imply
$\varpi\equiv2x\pmod p$ and hence
\[
 \varpi=2x-\frac{p}{\varpi}\equiv2x-\frac{p}{2x}\pmod{p^2}.
\]
This proves \eqref{eq:splitS}. Finally Lemma~\ref{lem:wronskian}
and \eqref{eq:unitroot} yield
$U_\pm\equiv p/\varpi\pmod{p^2}$, and thus
\[
 T_\pm=\frac{S_\pm+U_\pm}{2}
        \equiv\frac{\varpi+p/\varpi}{2}=x\pmod{p^2}.
\]
This proves \eqref{eq:splitT}.

\subsection{The inert-prime case}

We first give a formal cubic transformation. Set
\[
 A_j=\frac{(3j)!}{(j!)^3},\qquad
 \Phi(u)=\sum_{j\ge0} A_j u^j,\qquad
 u(z)=\frac{z^2(1-z)}{(1-3z)^3}.
\]
Then
\begin{equation}\label{eq:pullback}
 F(z)=\frac{1}{1-3z}\Phi(u(z)).
\end{equation}
For a verification, the factorial ratio gives
\[
 u(1-27u)\Phi''(u)+(1-54u)\Phi'(u)-6\Phi(u)=0.
\]
If $H(z)=(1-3z)^{-1}\Phi(u(z))$, the chain rule gives
\[
 (A(z)H'(z))'+(9z-3)H(z)
 =\frac{4z}{(1-3z)^3}D(u(z)),
\]
where
\[
 D(u)=u(1-27u)\Phi''(u)+(1-54u)\Phi'(u)-6\Phi(u).
\]
Thus $\mathcal L H=0$ and $H(0)=1$.
The coefficients of a formal solution of $\mathcal L F=0$
over $\Q$ are uniquely determined by its constant term
via \eqref{eq:recurrence}, including $g_1=3g_0$.
This proves \eqref{eq:pullback}.

Write $p=6h+5$ with $h\in\N$, and put
$m=2h+1=(p-2)/3$. In what follows $P_m(X)$ denotes the
Legendre polynomial, in the normalization
\[
 P_m(1-2v)=\sum_{j=0}^m(-1)^j\binom mj\binom{m+j}j v^j.
\]
We use only the finite polynomial congruence
\begin{equation}\label{eq:legendrepull}
 F_p(z)\equiv
 \sum_{j=0}^m A_j z^{2j}(1-z)^j(1-3z)^{p-1-3j}
 \pmod p.
\end{equation}
Indeed, $A_j$ is divisible by $p$ if $m<j<p$;
for coefficients of degrees less than $p$ in
\eqref{eq:pullback} only $j<p$ occur.
Also $(1-3z)^p\equiv1-3^p z^p$ modulo $p$.
Multiplying \eqref{eq:pullback} by $(1-3z)^p$ and
discarding terms of degree at least $p$ proves
\eqref{eq:legendrepull}, since each polynomial on the
right has degree at most $p-1$.
For $0\le j\le m$ we have
\[
 \frac{A_j}{27^j}=
 \frac{(1/3)_j(2/3)_j}{(j!)^2}
 \equiv(-1)^j\binom mj\binom{m+j}j\pmod p ,
\]
where $(a)_j=a(a+1)\cdots(a+j-1)$ and $(a)_0=1$.
Here $-m\equiv2/3$ and $m+1\equiv1/3\pmod p$.
Equivalently, in the localization where $1-3z$ is invertible,
\begin{equation}\label{eq:legendre}
 F_p(z)\equiv(1-3z)^{p-1}P_m(1-54u(z))\pmod p.
\end{equation}

Put
\[
 B=\binom{3h+3}{h+1}=\binom{(p+1)/2}{(p+1)/6}.
\]
The integers in these factorials are less than $p$, so $B$ is a
$p$-adic unit. We claim that
\begin{equation}\label{eq:Uinert}
 U_-\equiv\frac B3\ \ \t{and}\ \  U_+\equiv-\frac{2B}3\pmod p.
\end{equation}
To prove the first congruence, evaluate \eqref{eq:legendre}
and its derivative at $z=-1/3$. Since $m$ is odd and
$u(-1/3)=1/54$, the Legendre polynomial satisfies
$P_m(0)=0$. Also $u'(z)=2z/(1-3z)^4$. It follows that
\[
 S_-\equiv0\ \ \t{and}\ \ 
 U_-\equiv-\frac32 P_m'(0)\pmod p.
\]
The elementary Legendre identities
\[
 P_m'(0)=mP_{m-1}(0)\ \ \t{and}\ \ 
 P_{2h}(0)=\frac{(-1)^h}{4^h}\binom{2h}h
\]
follow, for example, from the Rodrigues formula
\[
 P_j(X)=\frac{1}{2^j j!}\frac{d^j}{dX^j}(X^2-1)^j.
\]
As $m\equiv-2/3\pmod p$,
\[
 U_-\equiv P_{m-1}(0)
   =\frac{(-1)^h}{4^h}\binom{2h}{h}
   \equiv\binom{3h+2}h=\frac B3\pmod p.
\]
Here $3h+2=(p-1)/2\equiv-1/2\pmod p$.

To obtain the second congruence in \eqref{eq:Uinert},
use the polynomial form \eqref{eq:legendrepull} at
$z=1/3$. The exponent $p-1-3j$ equals $1$ if $j=m$,
and is at least $4$ if $j<m$. Thus $S_+\equiv0\pmod p$
and only the term $j=m$ contributes to the first derivative:
\[
 U_+\equiv-2A_m\left(\frac{2}{27}\right)^m
         \equiv2^{m+1}\binom{2m}m\pmod p .
\]
Using $\binom{2m}{m}\equiv(-4)^m\binom{3h+2}{m}\pmod p$,
$3m=p-2$, and the oddness of $m$, we obtain
\[
 2^m\binom{2m}m\equiv
 -\frac12\binom{3h+2}{h+1}
 =-\binom{3h+2}{h}=-\frac B3\pmod p.
\]
This completes the proof of \eqref{eq:Uinert}.

Since $\varepsilon=(\frac p3)=-1$, Lemma~\ref{lem:wronskian}
and the fact that both residues in \eqref{eq:Uinert}
are nonzero give
\[
 S_+\equiv \frac{3p}{2B}\ \ \t{and}\ \ 
 S_-\equiv-\frac{3p}{B}\pmod{p^2}.
\]
This is \eqref{eq:inert}, completing the proof of
Theorem~\ref{thm:trunc}.

\section{A summation-by-parts proof of Theorem \ref{thm:dilation}}
\setcounter{equation}{0}

Throughout this section let $p>5$. Recall Jacobsthal's
congruence in the following form (cf. \cite[Lemma~4.1]{SunLucas}
and \cite[Lemma~6.1]{PMM}):
\begin{equation}\label{g:jac}
 \frac{\binom{pa}{pb}}{\binom ab}
 \in1+p^3ab(a-b)\Zp\qquad(0\le b\le a).
\end{equation}
For $k\ge1$, put $B(k)=\binom{2k}k$ and
\[
 L(k)=\frac{(-1)^k}{k^2}(B(k)-B(k/p)),\qquad
 M(j)=\sum_{k=1}^jL(k),
\]
where $B(k/p)$ is taken as zero if $p\nmid k$.
By \eqref{g:jac} with the central binomial coefficient,
\begin{equation}\label{g:point}
 L(k)\in p^{v_p(k)}B(k)\Zp .
\end{equation}
Indeed, if $p\mid k$ then $B(k)/B(k/p)$ belongs to
$1+p^{3v_p(k)}\Zp$, hence is a $p$-adic unit, and
division by $k^2$ loses only $2v_p(k)$ powers of $p$.
If $p\nmid k$, the assertion is immediate.

\begin{lemma}\label{g:block}
For every positive integer $j$, we have $M(j)\in j\Zp$.
\end{lemma}

\begin{proof}
We invoke \cite[Theorem B, case $e=2$]{PMM}.
In our notation, for every $h\ge1$ and every nonnegative
integer $a$, that result gives
\[
 \sum_{0<d<p^h/2}L(ap^h+d)\in p^h\Zp
 \quad\t{and}\quad
 \sum_{p^h/2<d<p^h}L(ap^h+d)\in p^h\Zp ,
\]
where $d$ runs over integers. If $h=v_p(j)>0$, partition
$1,\ldots,j$ into blocks
$ap^h+1,\ldots,(a+1)p^h$ of length $p^h$.
Every block sum lies in $p^h\Zp$ by the two shifted
half-block congruences and \eqref{g:point} at the right endpoint.
If $h=0$, the assertion follows from \eqref{g:point} alone.
\end{proof}

Write $N=pn$, $r=v_p(N)$.
For $0<k<N$ with $p\mid k$, Jacobsthal's congruence
\eqref{g:jac} gives
\[
 \frac{\binom Nk}{\binom{N/p}{k/p}}\in
       1+Nk(N-k)\Zp .
\]
Since this quotient is a unit, and since
\[
 k(N-k)\binom Nk^{\!2}
   =N^2\binom{N-1}{k-1}\binom{N-1}{k},
\]
we have
\begin{equation}\label{g:square}
 \binom Nk^{\!2}-\binom{N/p}{k/p}^{\!2}\in N^3\Zp .
\end{equation}
The difference is also zero at $k=0,N$.
Compare the sums in $g_N(-1)$ and $g_{N/p}(-1)$ by
reindexing the latter by the multiples of $p$.
The $k=0$ terms cancel, and the signs coincide at
multiples of $p$. By \eqref{g:square} and
$\binom Nk=(N/k)\binom{N-1}{k-1}$,
\begin{equation}\label{g:normalized}
 g_N(-1)-g_{N/p}(-1)
 \equiv N^2\sum_{k=1}^NL(k)F(k)\pmod{p^{3r}},
\end{equation}
where $F(k)=\binom{N-1}{k-1}^{\!2}$ for $1\le k\le N$.
For $1\le k<N$, the identity
$F(k+1)=(1-N/k)^2 F(k)$, together with integrality of
both $F(k+1)$ and $F(k)$, implies that
\[
 F(k+1)-F(k)\in p^{\max(0,r-v_p(k))}\Zp.
\]
By summation by parts,
\[
 \sum_{k=1}^NL(k)F(k)
 =M(N)F(N)-\sum_{k=1}^{N-1}M(k)(F(k+1)-F(k)).
\]
Lemma~\ref{g:block} shows that the first term and every
summand on the right belong to $p^r\Zp$.
As $v_p(N)=r$, \eqref{g:normalized} gives
$g_N(-1)-g_{N/p}(-1)\in p^{3r}\Zp=N^3\Zp$.
This concludes the proof.
\hfill$\square$

\end{document}